\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\NID}{\mathsf{NID}}
\newcommand{\N}{\mathbb N}

\allowdisplaybreaks[1]
\newcommand{\Pow}{\mathcal P}
\newcommand{\E}{\mathcal E}
\newcommand{\cov}{\twoheadrightarrow}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\List}{\mathop{\rm List}}
\newcommand{\GN}{\mathsf{G}}
\newcommand{\sh}{\mathsf{Sh}}
\newcommand{\rt}{\mathsf{RT}}
\newcommand{\bb}{\mathcal B}
\newcommand{\CC}{\mathcal C}
\newcommand{\dd}{\mathord\downarrow}
\title{Stability of non-deterministic inductive definitions\\under exact completion, realizability and sheaves}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdfauthor={Zhenyu Sun},pdftitle={Stability of non-deterministic inductive definitions under exact completion, realizability and sheaves}}

\begin{document}
\maketitle
\begin{abstract}
A non-deterministic rule requires a subset to meet the conclusion whenever it contains the premise. We ask when a small family of closed subsets can refine every closed subset through each of its elements. We require the same family to retain this property after every change of base. Bounded exact completion and predicative numerical realizability preserve and reflect it. Sheaves on a presented internal site preserve it under smallness and sheafification hypotheses.

For the initial set-theoretic universes, numerical realizability preserves and reflects non-deterministic inductive definitions for each fixed positive arity, for finitary rules and for arbitrary small premises. The proof uses a monomorphism to encode ground sets and a cover to represent realizability sets by ground sets with numerical labels. In the sheaf case the transfer to sets assumes that the ground universe locally presents small families. A real-line example explains why arbitrary premises require a separate locality argument.
\end{abstract}
\tableofcontents
\clearpage
\section{Introduction}

Let $R$ be a set of rules $A\Rightarrow B$ on a set $S$, with $A,B\subseteq S$. A subset $X\subseteq S$ is closed if for every rule, $A\subseteq X$ implies that $X$ meets $B$. The principle of non-deterministic inductive definitions ($\NID$) asks for a set $G$ of closed subsets such that
\begin{equation*}
     X\text{ closed},\quad x\in X
       \quad\Longrightarrow\quad
      (\exists g\in G)\ x\in g\subseteq X.
\end{equation*}
We use the pointed form of generation throughout. A singleton premise gives an elementary rule. More generally, $\NID_k$ allows premises enumerated by $k$ entries with repetitions, $\NID_{<\omega}$ allows arbitrary finite lists including the empty list, and $\NID_*$ denotes unrestricted NID.

Van den Berg~\cite[\S8]{B} asked whether NID is stable under exact completion, realizability and sheaves. A difficulty common to all three constructions appears even for the single rule $\{x\}\Rightarrow\{y,z\}$. A proof of membership of $x$ may lead to different answers on different representatives, with different numerical evidence, or on different parts of a cover. A family prepared only for global closed subsets need not have been tested against any of these variations.

\subsection{The transfer statements}

We formulate generation in a category with small maps. The property $\GN_\alpha$ of Definition~\ref{def} requires one small generating family locally over the parameters of the system. Its rows must work against every bounded closed predicate in every further context. No object of all closed predicates is required. For $\alpha=k\ge1$ and $\alpha=*$ we obtain the following transfers.
\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
\item For bounded exact completion with the covered small maps, $\GN_\alpha$ holds before completion if and only if it holds afterwards. Theorem~\ref{exact} gives the precise hypotheses on the embedding.
\item For numerical assemblies over a predicative category with small maps and their completion with the covered display maps, $\GN_\alpha$ holds in the ground category if and only if it holds in the realizability category. The two implications are proved separately in Sections~\ref{numerical} and~\ref{reverse}.
\item For a presented internal site with small codomain map, $\GN_\alpha$ passes from the ground category to the sheaves with pointwise small maps under the assumptions of Section~\ref{site}. Theorem~\ref{sheaf} asserts the forward implication.
\end{enumerate}
Under the small list assumptions of Lemma~\ref{lists} these results also hold for $\GN_{<\omega}$. The reduction to binary premises is the indexed counterpart of the arity comparison in~\cite{H}. The three constructions and their classes of maps are those of van den Berg and Moerdijk~\cite{I,II,III}. Numbered references to these papers refer to the arXiv versions listed in the bibliography.

\subsection{Representatives and witnesses}

In a quotient, we can require a row containing one representative to contain all representatives of that element. This gives a direct descent argument. A numerical predicate carries more information. Its membership evidence has to work uniformly in the input label. We keep the evidence as part of a ground atom and expose the closure program in the label of a generator. To go back, we duplicate a rule using a full family of relations between its premise and the natural numbers. This family can be fixed before any generator is known.

In a sheaf, an answer may be available only locally. An auxiliary atom records a covering sieve on which the answer is available. For a premise with a fixed number of entries we can pass to a common cover after generating. For an arbitrary small premise this step can fail, even on the real line. Locality must then be imposed in the ground system.

Section~\ref{material} compares these assertions with NID in a membership universe. Theorem~\ref{materialreal} gives the equivalence
\begin{equation*}
        V\models\NID_\alpha \quad\Longleftrightarrow\quad W\models\NID_\alpha
\end{equation*}
for the initial powerclass algebras $V$ in the ground category and $W$ in numerical realizability, including the finitary case. The difficulty is that a small object of a category need not have been given as the family of members of a set. For reflection we embed ground sets in the realizability universe. For preservation we represent a realizability set locally by a ground set of pairs, each carrying its own numerical label. These two constructions allow us to restrict attention to systems whose atoms can be coded by sets. The sheaf argument still requires the ground universe to present small families. We verify this condition for bounded exact completions of categories of definable classes.
\section{Local generation and covers}\label{local}

\subsection{Systems in a slice}

We work with positive Heyting categories with small maps in the sense of~\cite{I}. A cover is a regular epimorphism. A bounded subobject is one whose inclusion is small. In addition to finite limits, stable finite sums and images, we use small diagonals, the bounded Heyting operations, bounded quantification over small fibres, stability and descent of small maps, closure under composition and quotients, and Collection. The natural numbers are small where used.
All element arguments are in the internal language. In particular the existence of a representative of a quotient is local.

Write $\alpha=k$ for a fixed positive integer, and $\alpha=*$ for arbitrary small premises. In a context $I$, a system consists of small maps $S,R\to I$ and bounded subobjects $A,B\hookrightarrow R\times_I S$.
For $\alpha=k$ require internally, for each $r\in R_i$,
\begin{equation*}
       (\exists x_1,\ldots,x_k\in S_i)\quad
                   A_r=\{x_1,\ldots,x_k\}.
\end{equation*}
Repeated entries are allowed. For $K\to I$, a bounded $U\hookrightarrow K\times_I S$ is closed if internally
\begin{equation}\label{closed}
  (\forall t\in K)(\forall r\in R_{i(t)})\quad
     A_r\subseteq U_t\ \Longrightarrow\
        (\exists z\in S_{i(t)})\ B(r,z)\land U(t,z).
\end{equation}
Here $A_r\subseteq U_t$ abbreviates the internal universal test on the fibre $A_r$. The implication is required in every further context.

\begin{definition}\label{def}
The property $\GN_\alpha$ requires, for every context and every such system, a cover $J\cov I$, a small map $G\to J$, and a bounded closed $W\hookrightarrow G\times_I S$ such that for every $K\to J$ and every bounded closed $U\hookrightarrow K\times_I S$ one has
\begin{equation}\label{gen}
   (\forall t\in K)(\forall x\in U_t)(\exists g\in G_{j(t)})\quad
                       W(g,x)\land W_g\subseteq U_t.
\end{equation}
\end{definition}

The base cover and the generating family are fixed before any test is given. An index is allowed to have the same row as another index. For $k=1$ the premise is a singleton. We write $\GN_{<\omega}$ when each premise is locally enumerable by some finite list, possibly empty. Unless otherwise specified $\alpha$ denotes a fixed $k\ge1$ or $*$. We call a closed predicate a model of the system and write $W_g$ for a row of the family. Indexing by $R$ permits distinct occurrences of the same rule.

For a first example take one distinguished atom $\star$ and one rule from $\star$ for each member of a small family of requests. Generation through $\star$ lets us refine a simultaneous answer to all the requests.

\begin{lemma}[Indexed Fullness]\label{indexfull}
Suppose $\GN_1$ holds and $B\xrightarrow{p} A\to I$ are small maps. Locally over $I$ there is a small family of bounded subobjects $P_g\subseteq B_i$ mapping onto $A_i$ under $p$, such that every bounded $Q\subseteq B_i$ mapping onto $A_i$ contains some $P_g$. This assertion holds after every change of context.
\end{lemma}
\begin{proof}
Use atoms $1+B_i$ and impose $\{\star\}\Rightarrow p^{-1}(x)$ for $x\in A_i$. Retain the rows containing $\star$ and intersect them with $B_i$. The index restriction is bounded and each remaining row maps onto $A_i$. For any $Q$ as stated, generate through $\star$ in $\{\star\}\cup Q$. This proves the required refinement in the context of the test. Equivalently, the pairs consisting of a test parameter and a refining index cover the test context.
\end{proof}

This is axiom~(F) of~\cite[\S3.7]{I}. The argument gives an indexed version of the implication from elementary NID to Fullness in~\cite[Proposition~3.1]{B}. For the role of nullary rules see also the result of Ishihara and Nemoto reported in~\cite[Remark~3]{H}. Indexed Fullness follows from each $\GN_\alpha$, since singleton premises are permitted by repetition. For $B=A\times\N$ over $A$ it bounds multivalued assignments of numerical evidence, as needed in Section~\ref{reverse}.

\subsection{Collecting presentations}\label{collect}

A proposed family can be tested after a cover of the test context because validity of~\eqref{closed} and~\eqref{gen} is local.
If $\GN_\alpha$ supplies data on a cover $V\cov D$ over a small family $D\to I$, Collection allows a single cover of $I$ with a small family carrying those data and covering the pulled-back $D$. Indeed, apply Collection to $V\cov D$ and $D\to I$. This gives $J\cov I$ and a small $D'\to J$ with a map $D'\to V$ over $I$ such that $D'\cov J\times_I D$. Pull the data back to $D'$. No section of $V\to D$ is used.

Covering the rule indices only duplicates tests. Covering the atoms introduces several representatives of one atom, and the rules must force every closed predicate to treat them alike.

\begin{lemma}\label{sat}
Suppose $p:S'\cov S$ is a cover over $I$ between small objects of the slice. There is a system of the same arity on $S'$ whose closed bounded subobjects, in every context, are exactly the inverse images of closed bounded subobjects on $S$. Generation for the new system implies generation for the original system. One can also reindex rules along a cover from a small object without changing closedness.
\end{lemma}
\begin{proof}
Use all pairs with $p(x)=p(x')$ to impose the rules $\{x\}\Rightarrow\{x'\}$, with repetitions as appropriate.
The kernel pair is bounded by small diagonals. These rules force saturation. A saturated subobject $V$ equals $p^{-1}p[V]$ in the relevant slice, by the image formula. Images here are bounded by bounded existential quantification.

For unrestricted premises use $p^{-1}A_r\Rightarrow p^{-1}B_r$.
For fixed $k$ replace $r$ by all $(r,x_1,\ldots,x_k)$ with $A_r=\{p(x_1),\ldots,p(x_k)\}$.
This is a bounded, hence small, collection of indices over $I$, covering $R$ by the arity hypothesis and finite lifting along $p$.
Impose $\{x_1,\ldots,x_k\}\Rightarrow p^{-1}B_r$.
For saturated subsets these conditions are equivalent to the old ones, using a lift of an output in one direction and a lift of the input tuple in the other. In the unrestricted case use surjectivity pointwise in the inclusion test. Reindexing along a cover preserves and reflects the universal closure condition.

Take direct images of the generators upstairs. To generate below $U$ through $x\in U$, lift $x$, apply generation to $p^{-1}U$, and project. These operations commute with change of test context.
\end{proof}

\subsection{Finitary premises}

A finite premise may have many enumerations. The next reduction uses every enumeration. Its treatment of the empty list explains why pointed generation suffices in the presence of nullary rules.

\begin{lemma}[Finite lists]\label{lists}
Assume small list objects in slices with bounded occurrence, concatenation and list induction, stable under reindexing.
Then $\GN_{<\omega}\leftrightarrow\GN_2$.
\end{lemma}
\begin{proof}
For the nontrivial direction take atoms $\List(S)$.
Write $C\preceq D$ when each entry of $C$ occurs in $D$.
Use the following rules, repeating a singleton input to give a pair.
\begin{equation*}
 \{D\}\Rightarrow\{C\}\ (C\preceq D),\qquad
 \{C,D\}\Rightarrow\{C\cdot D\},\qquad
 \{C\}\Rightarrow\{[z]:z\in B_r\}\ (\mathrm{supp}(C)=A_r).
\end{equation*}
The last family uses all enumerations and includes the empty list for an empty premise. The index conditions are bounded.
An inhabited closed family $P$ contains the empty list. For $X=\{x:[x]\in P\}$, downward closure and induction by concatenation give $P=\List(X)$ as a subobject of $\List(S)$.
A local enumeration of $A_r$ therefore proves closedness of $X$.
Conversely $\List(X)$ is closed for each closed $X$. Take a binary generating family, keep just the rows containing the empty list and use their singleton predicates. To refine through $x\in X$, refine $\List(X)$ through $[x]$. The obtained row contains the empty list by downward closure. All constructions are bounded and commute with change of context. The converse uses the fact that a pair is a finite list. This proves the indexed version of the arity comparison in~\cite[Props.~17 and~20]{H}.
\end{proof}

The downward rule is essential to this use of pointed generation. Consider the step of introducing a fresh point $\star$ for nullary rules in~\cite[arXiv version, Lemma~19]{H}. On $\{x,b\}$ replace $\varnothing\Rightarrow\{b\}$ by $\{\star\}\Rightarrow\{b\}$. The family
\begin{equation*}
                   \bigl\{\{x\},\{b\},\{\star,b\}\bigr\}
\end{equation*}
generates for the new rule. Keeping just the rows containing $\star$ and removing $\star$ leaves only $\{b\}$, which cannot refine $\{x,b\}$ through $x$. The list construction forces the auxiliary element into every inhabited row and so avoids this loss.

\section{Bounded exact completion}\label{completion}

We first isolate the properties of the completion embedding used to transport a family and to test it on the other side. A functor is covering if every target object is covered by an object in its image.

A small map $p:X\to I$ is covered by $y(f):yA\to yB$ when there is a commutative square over a cover $yB\cov I$ with comparison $yA\cov yB\times_I X$ a cover. This definition fixes the small-map class used in the result.

\begin{theorem}\label{exact}
Let $y:\E\to\overline{\E}$ be a fully faithful covering positive Heyting functor, bijective on subobjects, preserving and reflecting small maps. Suppose every target small map is covered by an image of a source small map. Then
\begin{equation*}
                \E\models\GN_\alpha
                \quad\Longleftrightarrow\quad
                \overline{\E}\models\GN_\alpha .
\end{equation*}
\end{theorem}
\begin{proof}
\emph{Preservation.} Take a target system over $I$.
Choose presenting squares for $S\to I$ and $R\to I$ with bases $yB_S$ and $yB_R$. Cover $yB_S\times_I yB_R$ by $yM$. By fullness of the functor the two maps out of $yM$ lift to the source.
Pulling back both source maps along those lifts gives small maps $S',R'\to M$ with covers
\begin{equation*}
 yS'\cov yM\times_I S,\qquad yR'\cov yM\times_I R .
\end{equation*}
Reindex the rules by the second cover, then replace the atoms by the first cover, denoted $p$.

By Lemma~\ref{sat} it suffices to generate for the resulting saturated system. For fixed $k$ the new tuple condition refers to the old target atoms, which need not come from the source. Its extension, however, is a bounded subobject of $y(R'\times_M(S')^k)$. It lifts by the subobject bijection and reflection of small maps. The same applies to the kernel pair indexing the extra rules and to both rule predicates. The arity and closure sequents lift because $y$ preserves the Heyting operations and quantifiers and reflects inclusions.
Apply source generation and take its image. For every further test in the target, first cover its context by an image object. Its map to the new base and its bounded predicate lift to the source.
Source generation proves~\eqref{gen} on the cover, hence on the test.
Descend along $p$ by the lemma.

\emph{Reflection.} Start with a source system over $I$. Apply target generation to its image, obtaining $J\cov yI$ and $G\to J$. Take a covering square for this last map. It gives a source small map $D\to M$ and covers
\begin{equation*}
              yM\cov J,\qquad yD\cov yM\times_J G .
\end{equation*}
The composite $yM\to yI$ lifts to a cover $M\to I$ since the functor preserves images and reflects isomorphisms. Pull the rows back to $yD$. They are closed and still generate, since the second cover lifts a witnessing index locally. The predicate on $yD\times_{yI}yS$ now lifts to a bounded predicate on $D\times_I S$. For any source test over $M$, use generation on its image and reflect the sequent~\eqref{gen}. This proves the assertion with the single base cover $M\to I$.
\end{proof}

\begin{corollary}
For the bounded exact completion of a category with small maps,
$\GN_k$ for every fixed $k\ge 1$ and $\GN_*$ each hold before completion exactly when they hold after completion. This also applies to $\GN_{<\omega}$ under the list hypotheses in both categories.
\end{corollary}
\begin{proof}
The completion embedding has all the properties required in Theorem~\ref{exact} by~\cite[Theorem~5.2]{I}. The finitary case follows by Lemma~\ref{lists}. For an initial class of display maps the small-map statement concerns its covered class as in~\cite[Cor.~5.13]{I}.
\end{proof}

\section{Numerical realizability}\label{numerical}

To generate in assemblies we must account for the evidence carried by an assertion of membership. The ground system will use pairs $(x,v)$ consisting of an element and a number. We first fix a program for closure. A ground generator for that program will then carry exactly the evidence needed by the corresponding assembly predicate.

\subsection{Presentations and trackers}

Here $\E$ is a predicative category with small maps in the sense of~\cite[Appendix~B]{II}. In particular its natural numbers object is small. We use Kleene application internally, with recursive pairing and projections, universal evaluation and primitive recursive specialization. Specialization produces an index without evaluating the program it describes.
We use numerical assemblies with the usual partial recursive application and the exact completion with the covered display maps of~\cite[\S\S2--3]{II}. Denote this completion by $\rt(\E)$. It again satisfies the predicative small-map hypotheses~\cite[Corollary~3.5]{II}.
An assembly has a ground object of elements and an inhabited set or class of numerical labels for each element. A partitioned assembly has a single label for each element. A map is tracked if internally in $\E$ some index sends every label of an input to a label of its image. A cover requires a uniform operation sending every target label to a label of some preimage. The operation need only produce the label. We write $v_0$ for the first projection of a coded pair $v$.

For images, pullbacks and universal quantification we use the assembly formulas in~\cite[Definition~2.1 and the formulas preceding Proposition~2.2]{II}. Write $\beta(b)$ for the labels of $b$ in an assembly $(B,\beta)$. An image label is a label of some preimage. A pullback uses pairs of labels. For a subobject $(P,\rho)$ of $(B,\beta)$ and a map $f:(B,\beta)\to(A,\delta)$, evidence at $a$ for $\forall_f P$ consists of a pair $(u,h)$ with $u\in\delta(a)$ and
\begin{equation*}
    (\forall b\in f^{-1}(a))(\forall v\in\beta(b))
           \quad h(v)\dd\ \land\ h(v)\in\rho(b),
\end{equation*}
taking $\rho$ empty outside $P$. The underlying predicate holds precisely where such evidence exists. Since $\beta(b)$ is inhabited, this also entails the underlying universal assertion. We write $\dd$ for convergence. 
For a finite coproduct the label in summand $j$ is $\pair{j,v}$, where $v$ is a label in that summand. The injections supply the tag, and the program for a copairing reads it. The tag matters here. The untagged formula just before Proposition~2.2 of~\cite[arXiv version, p.~8]{II} would already fail for two singleton assemblies both labelled $0$. Map them to different points of a partitioned pair with labels $0,1$. A copairing on the untagged sum would have to return both labels on input $0$. With tags, sums of standard display maps are still display by the uniform recoding
\begin{equation*}
       \pair{j,\pair{u,w}}\ \longleftrightarrow\ \pair{u,\pair{j,w}},
\end{equation*}
where $w$ is the base label. After pullback, the program can project away the added parameter label and still recover the position $j$ of each input.

We also spell out the image convention for display maps. In the notation of~\cite[Definition~2.3 and proof of Proposition~2.8, (A10)]{II}, let $f:(B,\beta[f])\to(A,\delta)$ be standard display, with $j:I\hookrightarrow A$ its ground image. Put $\rho(a)=\bigcup_{f(b)=a}\beta(b)$ for $a\in I$. The image formula above gives the assembly $(I,\rho[j])$, since a preimage label already pairs a label in $\beta(b)$ with one in $\delta(a)$. Here $\rho$ is the bounded relation used to define the standard display inclusion. The ambient label in $\rho[j]$ must be retained unless it can be recovered from the other data.

\begin{lemma}\label{presentation}
After a cover of the base, a finite list of small objects of a slice of $\rt(\E)$ can be covered by partitioned assemblies over a common partitioned base, with small underlying ground maps. A bounded predicate on a small partitioned object over such a base has, after further base cover, a presentation by a small ground graph of membership labels. Conversely such a graph, with the ambient labels recoverable, presents a bounded predicate.
\end{lemma}
\begin{proof}
By~\cite[Cor.~5.13]{I} applied to the display maps in~\cite[\S2]{II}, the embedding of assemblies into the completion is fully faithful, covering and Heyting. Subobjects of an embedded assembly come from assemblies. Indeed, cover the domain of the subobject by an assembly and take the image of the resulting assembly map. Every completed small map is covered by a display map, and every display map is covered by a display map between partitioned assemblies~\cite[Lem.~2.10]{II}. For these the underlying map is small.
Take the finite fibre product of the presenting base covers over the given base and cover this product by a partitioned assembly. Its maps to the presenting bases are tracked by fullness, so we may pull back all presentations to this one base. Pullbacks of partitioned objects use paired labels and are again partitioned.

For the predicate, apply the first assertion to its total object, small over the base by composition. Write it as an image of a partitioned presentation over the new base. The image labels are the labels of preimages, by the formula preceding~\cite[Prop.~2.2]{II}. The graph of pairs of ambient elements and such labels is a small image over the base. The map to the ambient assembly is tracked, so one may include the ambient label explicitly by pairing, with uniform translations in both directions. Conversely use the small graph itself as a partitioned assembly, with the indicated label. Its projection to the base is tracked by recovering the ambient label and then the base label. It is display by~\cite[Lemma~2.10(2)]{II}. Its image in the ambient object is small over the base by quotients, hence its inclusion is small by small diagonals and pullback.
\end{proof}

\subsection{A system for each closure program}

\begin{theorem}\label{real}
Under these numerical assembly hypotheses,
$\E\models\GN_\alpha$ implies $\rt(\E)\models\GN_\alpha$.
\end{theorem}
\begin{proof}
\emph{Preparation.}
Use Lemma~\ref{presentation} to present the atoms. Apply Lemma~\ref{sat} in the completed category and reindex the resulting rules by a small partitioned presentation. For arity $k$ this gives literal input maps $s_1,\ldots,s_k$ on the new rule indices, including the kernel rules. Use Lemma~\ref{presentation} again on the conclusion predicate and, for $\alpha=*$, the premise predicate. All the refinements just described are finite in number. We now have a partitioned base $I$, atom assembly $S$ and rule assembly $T$, with labels
\begin{equation*}
                   \iota(i),\qquad \chi(x),\qquad \tau(t).
\end{equation*}
Atom and rule labels each compute their base label, and $\tau(t)$ computes the input labels for literal tuples. Write $B(t,y)$ for the ground collection of numerical labels of membership in the conclusion and $A(t,x)$ for the analogous collection in the arbitrary case. These graphs are small over $I$. Include the rule and element labels in these membership labels. All labels are fixed at this point.

\emph{Ground systems.}
For each $i$ use the following small set of atoms
\begin{equation*}
           Z_i=\{(x,v)\in S_i\times\N\mid v_0=\chi(x)\}.
\end{equation*}
A subset of $Z_i$ can specify multiple witnesses for each $x$.
For $e\in\N$, $t\in T_i$ and a numerical argument $w$ put
\begin{equation}\label{answers}
 C_e(t,w)=
 \{(y,d)\in Z_i\mid
       (\exists b\in B(t,y))\ e(\tau(t),w)\dd=\pair{b,d}\}.
\end{equation}
The notation $u\dd=v$ asserts convergence to the indicated value.
Multiple arguments are paired into one number. The program need not compute the underlying element $y$. Its two output labels must be valid for one and the same $y$.

For arity $k$, for every $t$ and tuple of $v_j$ with $(s_j(t),v_j)\in Z_i$, impose
\begin{equation}\label{tuple}
 \{(s_j(t),v_j)\mid 1\le j\le k\}
       \ \Rightarrow\ C_e(t,\pair{v_1,\ldots,v_k}).
\end{equation}
For arbitrary arity use every $(t,h)$ with $h\in\N$ satisfying
\begin{equation*}
  (\forall x\in S_i)(\forall a\in A(t,x))\quad
     h(a)\dd\quad\land\quad (x,h(a))\in Z_i .
\end{equation*}
Only for such pairs impose
\begin{equation}\label{arb}
       \{(x,h(a))\mid x\in S_i,\ a\in A(t,x)\}
                    \ \Rightarrow\ C_e(t,h).
\end{equation}
In particular an $h$ undefined on even one required witness does not index a rule. The sets of atoms, indices, premises and conclusions are small in the ground context $(i,e)$. Computation is expressed by bounded quantification over the small natural numbers.

\emph{Reading the closure sequent.}
For clarity, take a partitioned test context $K$ mapping to $I$ with label $\lambda(l)$ for $l\in K$. Suppose a bounded predicate $U$ on the pulled-back atoms is presented by labels
\begin{equation*}
        \pair{\lambda(l),v},\qquad v\in M_l(x),\qquad
        v_0=\chi(x).
\end{equation*}
One can arrange this by the lemma, using $v=\pair{\chi(x),u}$ for a label $u$ of a preimage in a partitioned presentation. Under further base changes the original $\chi,\tau,A,B$ stay fixed. Product labels include extra context labels, which are projected out and reattached with the current parameter. Let $M_l=\{(x,v)\in Z_{i(l)}\mid v\in M_l(x)\}$.

Closedness of $U$ gives, internally in the ground category,
\begin{equation}\label{good}
   (\exists p\in\N)(\forall l\in K)\quad p(\lambda(l))\dd\
          \land\ M_l\text{ is a ground model for }(i(l),p(\lambda(l))).
\end{equation}

Conversely, this condition suffices. For fixed arity the enumeration identifies the premise with the image of the tagged coproduct of the input maps. This image is stable under pullback. Over $t$ its labels are, up to uniform recoding, $\pair{j,\tau(t)}$ for positions $j$ at the indicated element. An inclusion tracker can be evaluated at all $k$ positions to give their membership witnesses $v_j$. Conversely a tuple of witnesses realizes inclusion by reading the entry selected by the position tag. This works when two positions name the same element and does not test equality in $S$.

For arbitrary premises, inclusion is universal quantification over the premise memberships above $t$. Once the parameter and rule labels are fixed, an inclusion witness is an index $h$ sending each $a\in A(t,x)$ to a member of $M_l(x)$. The condition on $(t,h)$ ensures definedness and the correct atom label. Containment of the left side of~\eqref{arb} in $M_l$ states the remaining membership condition. To make the conversion explicit put $L=\lambda(l)$. A label of the pulled-back premise has the form $\pair{L,a}$. A witness for inclusion sends it to a label of the form
\begin{equation*}
              \pair{\pair{L,a},\pair{L,v}} .
\end{equation*}
Projecting $v$ from this output gives $h(a)$. In the other direction pair $h(a)$ with $L$ and restore the premise label. Both conversions are uniform in the fixed parameters. When the premise is empty, every $h$ indexes a rule and the closure program still has to return an answer.

A tracker for~\eqref{closed} therefore takes the parameter label,
$\tau(t)$ and these input data and returns labels $b,d$ at a common output, as in~\eqref{answers}. Specializing the parameter by the $s$-$m$-$n$ theorem gives $p$ in~\eqref{good}. Conversely, given $p$, run $p(\lambda(l))$ on the rule label and the normalized input, reattaching the context to the result. The ground rule ensures that the output is defined and has a common witnessing element $y$.

\emph{Collecting the generators.}
Apply $\GN_\alpha$ in $\E$ to the ground systems over $I\times\N$.
By Collection applied to the projection $I\times\N\to I$, obtain a ground cover $J\cov I$, a small map $D\to J$ with $D\cov J\times\N$ over $J$, and, for every $a\in D_j$ above $e_a$, a small family of generators
\begin{equation*}
                 M_{a,g}\subseteq Z_{i(j)},\qquad g\in G_a
\end{equation*}
for the ground system at $(i(j),e_a)$. This generation holds in all further ground contexts. Give $J$ the label $\iota(i(j))$ so that $J\to I$ is an assembly cover. Use the partitioned index assembly
\begin{equation*}
       F_j=\sum_{a\in D_j}G_a,\qquad
       \gamma(j,a,g)=\pair{\iota(i(j)),e_a}.
\end{equation*}
Its map to $J$ is small by the partitioned display criterion. Define $W$ over this assembly by membership labels $\pair{\gamma(j,a,g),v}$ for $(x,v)\in M_{a,g}$. Its graph is small over the index and Lemma~\ref{presentation} gives boundedness.
Projection of $e_a$ from $\gamma$ satisfies~\eqref{good} for these ground models. Hence $W$ is closed.

\emph{Generating in all test contexts.}
After a cover of any test $K\to J$ we may use a partitioned $K$ and a normalized presentation of the test predicate $U$ as above.
Use the ground object
\begin{equation*}
   \mathrm{Good}=\{(l,e)\in K\times\N\mid
          M_l\text{ is a ground model at }(i(l),e)\}.
\end{equation*}
This is a bounded test. Over $\mathrm{Good}$ pull back the cover $D\cov J\times\N$ and apply ground generation. Descending the resulting existential statement gives, whenever $(l,e)\in\mathrm{Good}$ and $(x,v)\in M_l$, the assertion
\begin{equation}\label{use}
  (\exists a\in D_{j(l)})(\exists g\in G_a)\quad
  e_a=e\ \land\ (x,v)\in M_{a,g}\ \land\ M_{a,g}\subseteq M_l.
\end{equation}
This existential assertion lives in the ground category.

By closedness,~\eqref{good} supplies a program $p$ internally. We construct a generation tracker uniformly from $p$. The tracker on $\lambda(l)$ and the given membership evidence computes $e=p(\lambda(l))$, then
\begin{equation*}
      \gamma=\pair{\iota(i(l)),e},\qquad
      \pair{\gamma,v},\qquad
      \big(\pair{\gamma,v'}\longmapsto\pair{\lambda(l),v'}\big).
\end{equation*}
Here the last output is an index obtained by parameterization, and redundant product labels are suppressed. The base label is obtained from the context map. By~\eqref{use}, the first output labels some index $(a,g)$, the second witnesses membership of $x$ for that index, and the third tracks inclusion of the entire corresponding predicate in $U_l$. All three work for the same index. No algorithm selecting $a$ or $g$ is required. The transformation from $p$ to this tracker is uniform, so existential elimination in the internal ground logic suffices. There is no assumption that~\eqref{good} has a chosen global numeral as witness.

We have proved~\eqref{gen} on a cover of each test, which suffices.
Finally undo the rule reindexing and project along the original cover of atoms by Lemma~\ref{sat}.
\end{proof}

\section{Reflection from numerical realizability}\label{reverse}

A realized inclusion of predicates entails inclusion of their underlying elements. The converse may fail because the individual membership labels need not be obtainable by one program. For a finite premise we can store a witness for each position. For an arbitrary small premise we change the rule indices so that the needed labels are already present in the premise.

We use $\nabla_0 X$ for the partitioned assembly on a ground object $X$ giving every element label $0$. Every ground map between these objects is tracked. A ground cover between them is an assembly cover, since the constant program can return a preimage label. A bounded ground predicate on a small family can similarly be equipped with constant evidence. All occurrences of a parameter label below include the projections needed to recover the corresponding ambient labels.

\subsection{Extracting ground families}

Suppose a ground system has been lifted to a system with base and atoms labelled $0$. Its lifted rules will map to the original rules by a ground cover on index objects, and each conclusion will have the original elements with constant evidence. Use $\GN_\alpha$ in $\rt(\E)$ for this system. After refining the resulting base cover, present the generating index and its membership predicate by Lemma~\ref{presentation}. We obtain a partitioned base $J$ over $\nabla_0 I$, a small partitioned index $G$ over $J$ and a small ground membership graph. Indeed the predicate as a total object is small over $J$ by composition, so the graph presentation can be made after a base cover of $J$.
Pulling the family back along a cover of indices preserves generation because the existential index lifts locally.

A map between assemblies which is a cover in the completion is already a cover of assemblies, since the embedding preserves images and reflects isomorphisms. The assembly cover criterion therefore gives a ground cover $J\cov I$. If $\gamma(g)$ is the index label, write the membership evidence as $\pair{\gamma(g),v}$, with $v\in M_g(x)$, and put
\begin{equation*}
            X_g=\{x\in S_{i(g)}:(\exists v\in\N)\ v\in M_g(x)\}.
\end{equation*}
The $X_g$ form a bounded ground family by bounded image. We will verify closedness after forgetting the evidence for each of two specific lifts. Here is the test argument common to both.

For any ground $K\to J$, give $l\in K$ the label of its image in $J$. For a bounded ground test $U_l$ give membership the same parameter label paired with a constant. This is bounded by Lemma~\ref{presentation}. Suppose any realized premise inclusion forces $A_r\subseteq U_l$ in the ground logic and $U_l$ is ground closed. Then some $y$ belongs to both the conclusion and $U_l$. A program copying the parameter and returning the prescribed constants gives valid evidence at a common such $y$.
This proves closedness of the lifted test. Applying generation upstairs yields, for every $x\in U_l$, some $g$ over $j(l)$ with membership evidence at $x$ and a tracker of inclusion into the lifted test. Applying the latter to each membership label of $g$ gives $x\in X_g\subseteq U_l$ downstairs. This argument uses the image and universal-quantifier formulas in assemblies.
It makes no assumption that forgetting realizers preserves arbitrary implication.

\subsection{Finite tuples}

\begin{proposition}\label{finiteback}
For fixed $k\ge1$, $\rt(\E)\models\GN_k$ implies $\E\models\GN_k$.
\end{proposition}
\begin{proof}
Reindex each ground rule by all length-$k$ enumerations of its premise, a small cover. Give base, atoms, rule indices and conclusion membership constant labels. Use the image of the actual finite coproduct of the $k$ input maps as the premise in assemblies, with a position tag in its evidence. This realizes the internal $k$-tuple statement. A realized inclusion into a lifted ground test implies membership for all $k$ entries by evaluation at the tags. The preceding test argument applies.

If $A_r\subseteq X_g$, locally take an enumeration and by finite existential elimination obtain membership labels for all $k$ entries in this particular row. Together they realize the premise inclusion into that row, using the position tag.
Applying the row's closure tracker gives a common output in $B_r\cap X_g$. This is ground closedness for every original rule. The extracted family therefore proves $\GN_k$.
\end{proof}

\subsection{The evidence needed for arbitrary premises}

Here it would be circular to choose the premise evidence using the generators that we want to extract. Instead, the lifted system includes enough copies of each rule to accommodate every possible assignment of evidence.

\pagebreak[3]
\begin{theorem}\label{arbitraryback}
If $\rt(\E)\models\GN_*$ then $\E\models\GN_*$.
\end{theorem}
\begin{proof}
First restrict the hypothesis to singleton premises and use Proposition~\ref{finiteback} to obtain $\GN_1$ in $\E$. For a ground system over $I$, apply Lemma~\ref{indexfull} to $A\times\N\to A\to R$, where $A\to R$ is its premise family. This yields a cover $H\cov R$ and a small family of total relations over $H$. Apply Collection to $H\cov R\to I$. Over a cover $I'\cov I$ there is a small $D\to I'$ covering $I'\times_I R$, with a map to $H$.
Write $F_d$ for the pulled-back full family, and $r(d)$ for the rule. The dependent sum $\sum_{d\in D}F_d$ is small over $I'$. Use its pairs $(d,f)$ as duplicate rules. They cover the original indices over $I'$ because $A_r\times\{0\}$ is total, so each full family is inhabited, including over an empty premise.

Lift to assemblies over $\nabla_0 I'$, using constant labels on the atoms, the rule indices and the conclusion membership.
For $(d,f)$, use as premise membership at $x$ the labels
\begin{equation*}
        v\quad\text{with}\quad (x,v)\in f\subseteq A_{r(d)}\times\N
\end{equation*}
paired with the fixed ambient labels. This is a bounded predicate by Lemma~\ref{presentation}. Since $f$ is total, its ground support is all of $A_{r(d)}$. Thus an inclusion tracker into a lifted ground test forces actual inclusion for every $x$ by applying it to a label of $x$. The common test argument applies.

Extract the families $X_g$ as above. Work over the subobject of pairs $(g,r)$ where $A_r\subseteq X_g$. In this context the bounded relation
\begin{equation*}
             T_{g,r}=\{(x,v):x\in A_r,\ v\in M_g(x)\}
\end{equation*}
is total. Locally choose $d$ over $r$ and $f\in F_d$ contained in $T_{g,r}$. This is legitimate after the further change of base to the generator parameter, by indexed fullness. For this duplicate rule the program taking a premise label $v$ to $\pair{\gamma(g),v}$, stripping fixed tags as necessary, realizes the premise inclusion into the row. The program works even when the same $v$ labels several atoms, since $f\subseteq T_{g,r}$ verifies the required membership for each such atom. Row closedness supplies $y\in B_r\cap X_g$ in the ground logic. The same argument applies to empty premises. It uses a full family fixed before the generators are tested and does not select a function $x\mapsto v$ from a total relation.

This proves closedness for all original rules. Together with the test argument and composition of the base covers it gives the required ground generating family.
\end{proof}

\begin{corollary}
Under the stated numerical hypotheses, $\E\models\GN_\alpha$ if and only if $\rt(\E)\models\GN_\alpha$ for $\alpha=k\ge1$ and $\alpha=*$. With the list hypotheses of Lemma~\ref{lists}
on both sides, the same holds for finitary generation $\GN_{<\omega}$.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{real} with Proposition~\ref{finiteback}
and Theorem~\ref{arbitraryback}. Apply Lemma~\ref{lists} at $k=2$ for the last claim.
\end{proof}

\section{Sheaves on a presented site}\label{site}

An existential conclusion in a sheaf may have different witnesses on different arrows of a cover. We encode the cover by one new atom. Separate unary rules require the witnesses, one arrow at a time. This keeps the construction within the prescribed arity and avoids any simultaneous choice over the sieve.

\subsection{Local existence and smallness}

Let $\CC$ be an internal category with small codomain map $\mathrm{cod}:C_1\to C_0$. Assume a Grothendieck topology with a small family $\bb(d)$ of basic covering sieves at each $d$ and bounded incidence. A sieve covers precisely when it contains a basic covering sieve. Equip the sheaves with pointwise small maps, so that smallness is tested on the underlying families of sections in the ground category. We assume that these give a category with small maps and that sheafification $a$ is left exact and preserves pointwise small maps. We use the following properties of its unit. Sections of a sheafification are locally represented by presheaf sections, and equality of two images under the unit implies local equality of their representatives.

These hypotheses apply to the predicative construction of van den Berg and Moerdijk~\cite[Theorems~4.2--4.3, Proposition~4.4 and Theorems~4.8 and~4.10]{III}. There the two local properties follow by applying the description of matching families modulo agreement on a covering sieve twice. The Fullness assumption on the ground category in that construction follows here from Lemma~\ref{indexfull}. We do not assume the site subcanonical. Write $yd$ for the representable presheaf at $d$, interpreted as an indexed presheaf when $d$ varies.

We distinguish covers in the ground category, denoted by $\cov$, from covering sieves on the site. A ground existential may be witnessed after a ground cover. A sheaf existential at a stage requires local witnesses on a covering sieve, with these statements themselves read in the ground logic. We use the local surjectivity criterion for regular epimorphisms of sheaves~\cite[proof of Theorem~4.3]{III}.

\subsection{Encoding and assembling the generators}

\begin{theorem}\label{sheaf}
Under the stated site and smallness hypotheses,
$\E\models\GN_\alpha$ implies $\sh_{\E}(\CC)\models\GN_\alpha$.
\end{theorem}
\begin{proof}
Let $S,R,A,B$ be a system over a sheaf $I$. Work first in the ground category in the context of a stage $c$ and $i\in I(c)$.
Use ordinary atoms
\begin{equation*}
        (f,x),\qquad f:d\to c,\quad x\in S(d),\quad x\mapsto i|f .
\end{equation*}
For every $g:e\to d$ impose the restriction rule $\{(f,x)\}\Rightarrow\{(fg,x|g)\}$. Throughout this section repeat inputs to pad unary rules when arity is fixed.

\emph{Encoding a local witness.}
For $f:d\to c$, $r\in R(d)$ over $i|f$ and $U\in\bb(d)$ use an additional atom $[f,r,U]$. Include for each $g:e\to d$ in $U$ the rule
\begin{equation}\label{localout}
   \{[f,r,U]\}\ \Rightarrow\
          \{(fg,z)\mid z\in B_{r|g}(e)\}.
\end{equation}
Here and below $B_{r|g}(e)$ denotes the fibre at the indicated section. A rule for $f,r$ will have conclusion set $\{[f,r,U]\mid U\in\bb(d)\}$. This two-step encoding avoids having to choose a simultaneous family of witnesses over the sieve.

For $\alpha=k$ use one such rule from $\{(f,x_1),\ldots,(f,x_k)\}$ for each tuple of sections over $i|f$ at $d$ for which $d$ forces $A_r=\{x_1,\ldots,x_k\}$.
Explicitly all entries must belong to $A_r(d)$, and for any $g:e\to d$ and $x\in A_{r|g}(e)$, some basic cover of $e$ makes $x$ equal, on each arrow of the cover, to one of the corresponding restricted entries. This condition is bounded. Such tuples exist locally by the internal arity assumption.

For $\alpha=*$ the rule for $f,r$ has as premise
\begin{equation*}
             \{(fg,x)\mid g:e\to d,\ x\in A_{r|g}(e)\}.
\end{equation*}
In this case also include all locality rules
\begin{equation*}
  \{(fg,x|g)\mid g\in U\}\ \Rightarrow\ \{(f,x)\}
                  \qquad (U\in\bb(d)).
\end{equation*}
The ordinary and additional atoms are disjointly tagged. All objects of indices and all indicated premises and conclusions are small in the stage context, by the site hypotheses and pointwise smallness.
For example the indices of obligations over $(f,r,U)$ are a bounded subobject of the arrows into $d$, and all arrows quantified over in the tuple condition have a specified target.
No smallness of the total object of stages is needed for this count. Thus the ground principle of exactly the indicated arity applies.

\emph{From ground models to subobjects.}
Let $P$ be the ordinary part of a ground model. It is stable under restriction. Its local closure is
\begin{equation*}
  (f,x)\in jP
  \quad\Longleftrightarrow\quad
  (\exists U\in\bb(d))(\forall g\in U)\ (fg,x|g)\in P .
\end{equation*}
This is bounded. Pullback stability and transitivity of covering sieves give restriction stability and locality of $jP$. For the latter, the sieve of arrows where membership in $P$ holds covers locally on a cover, hence covers. This proof does not select a cover for every member of another cover simultaneously. In the unrestricted case $P=jP$ by the locality rules.

More generally, for a bounded subpresheaf $Q\hookrightarrow F$, the inverse image of $aQ$ along $F\to aF$ is the local closure $jQ$. A section whose image belongs to $aQ$ agrees locally, after applying the unit, with a section in $Q$. A further cover gives equality in $F$, and composition of covers gives local membership in $Q$. The reverse implication follows by locality of membership in $aQ$. For varying $c$ this calculation will be applied to the internally indexed sums of representables below.

We shall also compose two local existence assertions. If $U$ is a basic cover and every $g$ in $U$ admits a basic cover $V$ witnessing the second assertion, apply Collection over $U$ to obtain a small family of pairs $(g,V)$ covering $U$. The composites $gh$ for these pairs and $h\in V$ form a small sieve. It covers by local character and gives the desired witnesses. This argument avoids choosing $V$ as a function of $g$.

We verify~\eqref{closed} for the predicate $jP$ on the representing sections, which suffice locally. In the unrestricted case the premise of~\eqref{closed} puts every indicated atom in $P$. The rule yields a covering sieve and~\eqref{localout} gives the local witnesses.
For arity $k$, first pass to a cover enumerating the inputs. Under the premise of~\eqref{closed}, all entries are in $jP$. On a common refining cover all $k$ belong to $P$, since finitely many covering sieves have covering intersection. The restricted tuple still enumerates the premise. Apply the rule there and use~\eqref{localout}. Composing covers proves the required local existence.

In the other direction take a bounded closed predicate $X$ on the stage, represented on ordinary atoms by its restriction to $yc$.
Adjoin every $[f,r,U]$ for which all obligations in~\eqref{localout}
are met in $X$. This is bounded. Internal closedness supplies some such basic cover whenever an encoded premise holds. Stability and locality give the other rules. Hence this is a ground model. Any ground generator inside it through an ordinary atom gives a $jP$ through the atom with $jP\subseteq X$. All arguments hold with extra ground parameters.

\emph{Assembling a small family.}
Put $D=\sum_c I(c)$. The ground construction gives a cover of $D$ carrying a small family of local predicates as above. To have these available at every restriction, apply Collection as in Section~\ref{collect} to the small family of arrows $f:d\to c$ over $(c,i)\in D$, using the pullback of the cover along $(c,i,f)\mapsto(d,i|f)$. This gives $U_0\cov D$ and, over each $u\in U_0$ above $(c_u,i_u)$, a small family of indices covering the incoming arrows. For every such index over $f$ we have a small family of predicates at $(d,i_u|f)$.
Use their dependent sum $H_{u,f}$, retaining the indices. It still generates in every further ground context.

Form presheaves and maps, with the sums interpreted internally,
\begin{equation*}
  L=\sum_{u,\ f:d\to c_u,\ h\in H_{u,f}}yd
       \ \longrightarrow\ P_0=\sum_{u\in U_0}yc_u
       \ \longrightarrow\ I .
\end{equation*}
The first arrow acts by $f$, the second by $i_u$. Over $(u,g)$ at $e$, the first fibre consists of $(f,h,k:e\to d)$ with $fk=g$.
For fixed $(u,g)$ this is a bounded subobject of the small sum over arrows $f$ into $c_u$, indices $h\in H_{u,f}$, and arrows $k$ into $d$. The tests on the domain of $k$ and on $fk$ are bounded by small diagonals. The second map is pointwise covering since $U_0\cov D$, using the identity arrow. Define a bounded subpresheaf $W_0\subseteq L\times_I S$ by testing $(k,x)$ in the local predicate indexed by $h$. It is stable by construction. Its sheafification $aW_0$ over $aL$ has the same membership on these representatives, by locality of the predicates. More explicitly, for the unit $\eta:L\times_I S\to a(L\times_I S)$ this says
\begin{equation*}
             \eta^{-1}(aW_0)=jW_0=W_0.
\end{equation*}
The first equality is the local representation argument just given. In the second equality the index $h$ is fixed under restriction of the representable diagram, so locality of its predicate applies. Left exactness identifies the ambient object with $aL\times_I S$. The map $aL\to aP_0$ is small and $aW_0$ is bounded by the sheafification hypothesis. Also $aP_0\cov I$.

For a test over $aP_0$, work locally with a representative $(u,g)$ of its base and a section of the test through the given point. Pull the test predicate back to that stage, at $(e,i_u|g)$. The family $H_{u,g}$ gives a predicate containing the point and lying in the test at all restrictions. Explicitly, for a test section $l$ at $e$ and bounded test predicate $U$, use the ground predicate
\begin{equation*}
        X_l(k,x)\quad\Longleftrightarrow\quad
                     (l|k,x)\in U(e')\qquad(k:e'\to e).
\end{equation*}
The restriction maps and the sheaf property make this predicate stable and local. The test closure sequent supplies the local conclusions needed in its ground extension. For the selected $h\in H_{u,g}$ the section $(u,g,h,1_e)$ of $L$ lies over $(u,g)$. Its restriction along any $k:e'\to e$ is $(u,g,h,k)$. Membership of $x$ in this row says precisely that $(k,x)$ belongs to the selected local predicate. Hence $X_l(k,x)$ holds. This proves inclusion for the same $h$ at every restriction, which is the universal assertion in~\eqref{gen}. Local representatives suffice by the unit properties. The existential choice of $h$ may itself be local in the ground parameters. Closedness was verified on all representing sections.
No preservation of implication by sheafification is invoked.
\end{proof}

\begin{corollary}
With the small list hypotheses in both categories, finitary generation is preserved under the hypotheses of Theorem~\ref{sheaf}.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lists} in the ground category, transfer the binary principle and use the same lemma in the sheaves.
This argument permits locally varying lengths of the original premises and includes empty premises.
\end{proof}

\subsection{Why the arbitrary-premise case needs locality}

Consider externally the ordinary site of opens of $\mathbb R$, presented by all covering sieves, with the sheaf of locally constant maps to the discrete set $\{a_1,a_2,\ldots,b\}$. Use the single rule whose premise is the subsheaf of maps taking values among the $a_n$ and whose conclusion is the singleton $b$. At the stage $\mathbb R$ put
\begin{equation*}
             U_n=(-1/n,1/n),\qquad V=\mathbb R\setminus\{0\}.
\end{equation*}
For a locally constant section $s$ on $W$, put $s\in P(W)$ if $s^{-1}(b)\subseteq V$ and, for each $n$,
\begin{equation*}
             s^{-1}(a_n)\subseteq U_n
                      \quad\text{or}\quad
             s^{-1}(a_n)\subseteq V.
\end{equation*}
This is stable under restriction. If an open $W$ contains $0$, some constant section $a_n$ over $W$ fails its test, since $W$ cannot be contained in all $U_n$. Thus the unrestricted ground premise cannot fire there. On opens contained in $V$ the conclusion is available everywhere, and one can include the token for the maximal sieve. This gives a ground model when the locality rules are omitted.

However, $jP$ contains each $a_n$ over all of $\mathbb R$, by the cover $\{U_n,V\}$. More generally every locally constant section of the premise belongs locally by restriction to its open fibres. There is still no local witness for $b$ near $0$. Thus $jP$ fails the original closure condition. The extra rules ensure $P=jP$ before the unrestricted implication is used.
The failure is that local closure can enable an unrestricted premise without supplying its conclusion.

\section{From indexed families to sets}\label{material}

Structural generation quantifies over every small family. A set-theoretic assertion quantifies over families arising as the members of a set. We describe the relation between the two formulations and show how the required presentations can be transported through numerical realizability.

\subsection{Local presentations by members}

Let $V\cong\Pow_s V$ be a fixed point of the small powerclass functor. A map from $I$ to $\Pow_s V$ classifies a subobject of $I\times V$ small over $I$. Write $E_V(a)\to I$ for the family of members classified by $a:I\to V$. Use the associated extensional membership and suppose $V$ interprets the elementary set operations needed for pairs, finite tuples and rule systems. Membership is bounded. The notation $V\models\NID_\alpha$ means validity of the sentence in the internal logic, with arbitrary parameter contexts and local witnesses for existential quantifiers. Testing just the global elements of $V$ would not suffice.

We say that $V$ \emph{presents small families} if every small $S\to I$ is, after a cover of $I$, covered over the new base by some $E_V(a)$.

\begin{lemma}\label{coding}
For a small family $S\to I$ the following conditions are equivalent locally over $I$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Some $E_V(a)$ covers $S$.
\item There is a monomorphism $S\hookrightarrow I\times V$ over $I$.
\item The family $S$ is isomorphic over $I$ to some $E_V(b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Given $p:E_V(a)\cov S$, send $s$ to the set of $x\in a$ with $p(x)=s$. The fibre is small by smallness of the diagonal and of $E_V(a)\to I$. Equal codes over the same base point give equal elements of $S$, since a local member of the first fibre belongs to the second. This proves (ii). Classifying the small family in (ii) gives (iii). The identity cover gives (i).
\end{proof}

\begin{proposition}\label{bridge}
For $\alpha=k\ge1$ or $\alpha=*$, $V\models\NID_\alpha$ is equivalent to the requirement of Definition~\ref{def} for systems whose atom family satisfies Lemma~\ref{coding}. There is no coding requirement on rule indices or test contexts. In particular $\GN_\alpha$ implies $V\models\NID_\alpha$, with the converse if $V$ presents small families.
\end{proposition}
\begin{proof}
Assume the restricted generation property. Take the member families of a material system in an arbitrary context. They are small and the two sides of each rule give bounded predicates. Apply Definition~\ref{def}. Each row is small over its index and therefore determines a set in $V$. The image of $G\to J\times V$ classifying these rows is small over $J$ by closure under quotients. Classifying this image gives a set of generators. Every material test gives a bounded test in~\eqref{gen}, and the base cover witnesses the existential quantifier.

Conversely assume $V\models\NID_\alpha$. For a system as in the statement, after a cover use Lemma~\ref{coding} to identify the atoms with the members of one set. Each of the two sides of an indexed rule is small over the rule index. Classify both sides and take the image of the map sending each rule to their ordered pair. This image is small over the base and hence gives a material rule set. The cover onto the image forgets only repetitions. Material generation now gives a set of rows locally. Every bounded test on the atoms in any further context is small over that context and so classifies as a set in $V$. Applying material generation gives~\eqref{gen} for the member family of the set of rows. All base covers compose.
\end{proof}

\begin{corollary}\label{materialsheaves}
Under the hypotheses of Theorem~\ref{sheaf}, let $V$ and $W$ be such universes in the ground and sheaf categories. If $V$ presents small families, $V\models\NID_\alpha$ implies $W\models\NID_\alpha$ for each fixed positive arity and for arbitrary small premises.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{bridge} in the ground category, then Theorem~\ref{sheaf} and the forward direction of Proposition~\ref{bridge} in the sheaves. If both universes validate the binary--finitary equivalence, the case $k=2$ also gives preservation of finitary NID.
\end{proof}

\subsection{The initial algebra under exact completion}

\begin{proposition}\label{exactmaterial}
Let the source of the bounded exact completion have powerclass objects (the axiom $\mathrm{PE}$) and an initial $\Pow_s$-algebra $V$. Then the universes before and after completion agree on every first-order set-theoretic sentence, in particular on each version of NID.
\end{proposition}
\begin{proof}
We recall the initial-algebra argument of~\cite[Prop.~6.7, Thm.~7.3 and the proof of Thm.~8.5]{I}.
The completion embedding commutes with small powerclasses, so $yV$ is a fixed point for the target functor. Any subalgebra would lift to a subobject of $V$ by the subobject bijection.
Its structure map lifts by fullness and compatibility with the powerclass functor, and its algebra equation reflects by faithfulness. Thus there is no proper subalgebra. The fixed-point criterion gives initiality of $yV$. The membership relation is transported along the powerclass comparison. Induction on formulas now gives the assertion since $y$ is Heyting and reflects subobject inclusions. This proof needs no hypothesis that every small object has a presentation by members of $V$.
\end{proof}

\paragraph{An application to definable classes.}
Let $T$ be a set theory extending the base theory $\mathsf{RST}$ of~\cite[\S8]{I}, and use the category $\E[T]$ of definable classes, with maps whose fibres are sets as small maps. Its universe $V[T]$ is the class of all sets. The powerclass and initiality hypotheses of Proposition~\ref{exactmaterial} hold by~\cite[Remark~8.1 and Proposition~8.3]{I}. Every small family $S\to I$ has a code over $I$, since sending $s$ to its base point and $s$ itself embeds $S$ in $I\times V[T]$.

The same presentation property holds in the bounded exact completion. Indeed a small map there is covered after base change by $yS\to yI$ for a small map $S\to I$ as above. Applying $y$ to the graph embedding gives an embedding over $yI$ into $yI\times yV[T]$. By Lemma~\ref{coding} the presenting family is a member family, and composing its cover with the comparison map gives the required presentation.

Consequently, if $T\vdash\NID_\alpha$, the initial universe of this completion satisfies $\NID_\alpha$ by Proposition~\ref{exactmaterial}. Using the completion as ground category, Corollary~\ref{materialsheaves} gives $\NID_\alpha$ in any sheaf universe satisfying its site and universe hypotheses. Here $\alpha=k\ge1$ or $\alpha=*$. The family presentations in this argument require no projectivity.

\subsection{A monomorphism and a cover}

In the numerical setting of Section~\ref{numerical}, let $V$ and $W$ be the initial $\Pow_s$-algebras in $\E$ and $\rt(\E)$, respectively. Powerclass objects exist by~\cite[Corollary~6.11]{I}, and the initial algebras are indexed~\cite[Theorems~7.3--7.4]{I}. We do not assume that $\Pow_s$ takes small objects to small objects. We will use two ways of reading a ground set in $W$. Ordinary membership will give distinct codes for distinct ground sets. Recording a number at each occurrence of a member will allow us to represent every set in $W$ locally.

\begin{lemma}\label{collapse}
In a category with small maps and powerclass objects let $W\cong\Pow_s W$. Suppose a relation $\prec$ on $A$ has small predecessor families and admits induction for all subobjects of $A$. There is a unique map $c:A\to W$ satisfying
\begin{equation}\label{recursion}
              c(x)=\{c(y):y\prec x\}.
\end{equation}
If $\prec$ is extensional, then $c$ is monic.
\end{lemma}
\begin{proof}
We use partial solutions, as in the recursion argument of~\cite[proof of Theorem~6.13]{I}. Consider the subobject of $\Pow_s(A\times W)$ consisting of functional graphs whose domains are downward closed and which satisfy~\eqref{recursion} wherever defined. Explicitly, at each $(x,z)$ in such a graph $F$ we require
\begin{equation*}
      (\forall w\in W)\quad
         w\in z\ \longleftrightarrow\ (\exists y\prec x)\,(y,w)\in F .
\end{equation*}
The condition defining the object of partial solutions need not be bounded. Only the individual graphs must be small. By induction on $x$, any two such graphs defined at $x$ agree there. Indeed they agree at every predecessor, so the sets of predecessor values coincide.

Induct again to show that some such graph is defined at $x$. Assuming this for every predecessor, the pairs of a predecessor and a graph defined there cover the small family of predecessors. Collection gives, locally in the parameter $x$, a small family of these pairs still covering the predecessors. The union of the graphs is small by composition and images. It is functional by agreement, and the equation holds throughout its domain since each contributing graph already included every predecessor of each point of its domain. Adjoin the pair of $x$ and the set of predecessor values. This set exists by smallness of the predecessor family and classification of its image. If the graph already had a value at $x$, that value is the one just specified. The enlarged graph proves the induction step.

The relation of lying in some partial solution is total and single-valued, so defines a map in the regular category. Downward closure gives~\eqref{recursion}, and induction gives uniqueness. Finally assume extensionality and induct on $x$ to prove that $c(x)=c(x')$ implies $x=x'$ for every $x'$. Each predecessor on either side has a match on the other with the same value. The induction hypothesis at the predecessor on the $x$ side identifies the two. Extensionality of $\prec$ finishes the proof.
\end{proof}

In the effective topos, van den Berg and Moerdijk~\cite[Proposition~5.2 and the discussion following it]{II} use a recursive realizer for uniformity and describe trees with numerical labels on their edges. Here we work internally over $\E$. We need both an injective coding and a covering map, for different directions of the argument.

Use $\bar n$ for the numeral in $V$ obtained by iterating ordinal successor from the empty set. This gives a monomorphism $\N\to V$. Indeed no successor is empty and union recovers a transitive ordinal from its successor, so induction on one numeral with the other arbitrary proves injectivity. Write $p(n,y)=(\bar n,y)_V$ for the Kuratowski pair in $V$.

\pagebreak[3]
\begin{lemma}\label{groundmono}
There are maps $m,\theta:\nabla_0 V\to W$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $m$ is monic and sends $x$ to the set of images under $m$ of its ground members, with constant labels on the family of ground members.
\item $\theta$ is a cover. The members of $\theta(x)$ are the image under $(n,y)\mapsto\theta(y)$ of
\begin{equation}\label{names}
      T_x=\{(n,y)\in\N\times V:p(n,y)\in x\},
\end{equation}
where the pair $(n,y)$ carries label $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The two predecessor relations.}
In the first case take triples $(x,0,y)$ with $y\in x$. In the second take $(x,n,y)$ with $(n,y)\in T_x$. Give each triple label $n$ and take the image in $\nabla_0 V\times\nabla_0 V$ on the coordinates $(y,x)$. Thus a label for $y\prec x$ is any $n$ occurring at this pair.

Both triple projections to $x$ are display maps. In the second case $y\in\bigcup\bigcup x$, so the ground fibre is a bounded subobject of the small family $\N\times\bigcup\bigcup x$. The first case uses the member family itself. Smallness of the predecessor projections follows by quotients. Denote the triple object by $\mathcal D$ and its image by $R$. The cover $\mathcal D\cov R$ is over both $x$ and $y$. For any subobject $M$ of $\nabla_0 V$, the assertion that every predecessor of $x$ belongs to $M$ is unchanged if tested on $\mathcal D$ in place of $R$. Indeed, in each context the relevant inclusion can be checked after pulling back along this cover. This also explains why distinct numbers attached to one predecessor must all be tested.

\emph{Induction with numerical evidence.}
In the ground category both relations admit induction, also with parameters. This is ordinary membership induction in the first case. For the second let $P$ be progressive for the indicated predecessors. Strengthen $P(x)$ by requiring $P$ also at all members of $x$ and at all their members. If the strengthened assertion holds at every member of $x$, then $P(y)$ holds whenever $p(n,y)\in x$, since
\begin{equation*}
        y\in\{\bar n,y\}\in p(n,y)\in x .
\end{equation*}
Progressiveness gives $P(x)$, completing the strengthened step. Ground membership induction applies to every subobject in a slice. Indeed, in any slice a small family of elements of a progressive subobject of $V$ classifies a set all of whose members lie in that subobject. Progressiveness puts the set there as well. This gives a subalgebra, and indexed initiality excludes a proper one. Only the family just classified had to be small.

Now let an inductive subobject of $\nabla_0 V$ be represented by an assembly with labels $M(x)$, empty off its support. This is possible by the subobject correspondence in Lemma~\ref{presentation}. The graph of labels need not be bounded. Write $D(x,n,y)$ for the ground condition defining the relevant triples. The induction step gives internally a tracker $t_0$ taking evidence of the universal premise to a label in $M(x)$. An input for a predecessor has label $n$. On the pullback, evidence for the predicate is a pair of $n$ with a label in $M(y)$. More precisely, the premise is obtained by quantifying along $\mathcal D\to\nabla_0V$ the inverse image of $M$ under the other projection. These are assembly maps, and the embedding preserves this universal quantifier. Let $b(h)$ be an index for $n\mapsto\pair{n,h(n)}$ and define
\begin{equation*}
       t(\pair{0,h})\simeq t_0(\pair{0,b(h)}).
\end{equation*}
Here $\simeq$ denotes equality of partial computations. Computing the index $b(h)$ never runs $h$. By the universal quantifier formula of Section~\ref{numerical} this normalized $t$ satisfies, for all $x,h$,
\begin{equation}\label{fixed}
 \begin{aligned}
 &(\forall n,y)\bigl(D(x,n,y)\Rightarrow[h(n)\dd\ \land\ h(n)\in M(y)]\bigr)\\
 &\hspace{17mm}\Longrightarrow\
      t(\pair{0,h})\dd\ \land\ t(\pair{0,h})\in M(x).
 \end{aligned}
\end{equation}
Let $K\hookrightarrow\N$ consist of the indices $t$ satisfying~\eqref{fixed}. This subobject need not be bounded. The construction from $t_0$ gives a cover $K\cov 1$. Work over $K$ with its parameter $t$.

We need an index $h_t$ satisfying $h_t(n)\simeq t(\pair{0,h_t})$ for all $n$. Let $s(d,z)$ index the program $n\mapsto d(z,n)$. Choose $d$ by specializing the program
\begin{equation*}
             (t,z,n)\longmapsto t(\pair{0,s(z,z)})
\end{equation*}
at $t$ and put $h_t=s(d,d)$. This gives the required partial computation, uniformly in $t$. Its convergence is a separate assertion. Consider the subobject of $K\times V$ given by
\begin{equation*}
               P_t(x)\quad\Longleftrightarrow\quad
                  h_t(0)\dd\ \land\ h_t(0)\in M(x).
\end{equation*}
Assume $P_t$ at all predecessors of $x$. Given any triple $D(x,n,y)$, the induction hypothesis at $y$ gives convergence of $h_t(0)$ with a label in $M(y)$. Since $h_t(n)\simeq h_t(0)$, this proves the entire antecedent of~\eqref{fixed}. The argument does not decide whether the fibre of triples is inhabited. The consequent of~\eqref{fixed} gives convergence of $t(\pair{0,h_t})$ with a label in $M(x)$, hence $P_t(x)$ by the defining partial computation. Indexed ground induction proves $P_t(x)$ for every $x$ over $K$.

It follows in the ground logic that
\begin{equation*}
    (\exists h\in\N)(\forall x\in V)\quad
                  h(0)\dd\ \land\ h(0)\in M(x).
\end{equation*}
Indeed $t\mapsto h_t$ gives this witness over the cover $K\cov 1$. The quantifier over $x$ is inside the scope of a single index. Since every $x$ has ambient label $0$, this proves that the support is all of $V$ and tracks the inverse to the inclusion. Thus the predecessor relation admits induction in the completion. We have not chosen a global element of $K$.

Lemma~\ref{collapse} now gives $m$ and $\theta$ with the indicated equations. For $m$ the predecessor relation is extensional. Represent the subobject of pairs having equal predecessor fibres by an assembly $P$ with projections $a,b:P\to\nabla_0 V$. The two pullbacks of the predecessor relation over $P$ agree as subobjects in the completion. They already agree in assemblies by full faithfulness. Forgetting labels preserves these pullbacks, so the ground member families of $a$ and $b$ agree over the underlying object of $P$. Ground extensionality gives $a=b$ by faithfulness of the forgetful functor. This proves the required extensionality and hence monicity of $m$. No preservation of implication by that functor is needed.

\emph{Why the labels make $\theta$ a cover.}
Let $H\hookrightarrow W$ be its image. We show that $H$ is a subalgebra. Take any $B\hookrightarrow I\times H$ small over $I$. Pull the cover $\nabla_0 V\cov H$ back along $B\to H$. In $\rt(\E)$ use Collection over $B\to I$ to obtain a small refinement carrying lifts after a base cover. Applying Lemma~\ref{presentation} to this refinement gives a composite cover $J\cov I$ and a partitioned assembly $D$ small over the partitioned base $J$, with a cover $D\cov B_J$ and a lift $u:D\to\nabla_0 V$ over $H$. This last map is an assembly map by fullness. Only $D,J$ and $\nabla_0 V$ need assembly presentations here. The objects $B,H,W$ may be arbitrary objects of the completion. Write $\delta(d)$ and $\iota(j)$ for the two labels. Form in the ground category
\begin{equation*}
             x_j=\{p(\delta(d),u(d)):d\in D_j\}.
\end{equation*}
The underlying ground map $D\to J$ is small by the choice of presentation. Thus the displayed image in $J\times V$ is small over $J$. Its classifying map into $V$ gives an assembly map $x:J\to\nabla_0 V$ tracked by the constant zero program.

Over $J$ the family $T_{x_j}$ carries labels $\pair{\iota(j),n}$. The map
\begin{equation*}
             d\longmapsto(j,\delta(d),u(d)),\qquad d\in D_j,
\end{equation*}
is an assembly cover of this family. Its tracker recovers $\iota(j)$ from $\delta(d)$. For the reverse label operation use injectivity of $p$ and the definition of $x_j$ to obtain
\begin{equation*}
 p(n,y)\in x_j\ \Longrightarrow\
    (\exists d\in D_j)\bigl(\delta(d)=n\ \land\ u(d)=y\bigr).
\end{equation*}
The second projection of $\pair{\iota(j),n}$ therefore supplies a preimage label. It need not distinguish elements of $D_j$ with the same label.

Write $T_x$ for the family of triples over $J$. In $\rt(\E)$ the lift $u$ gives equal composites
\begin{equation*}
\begin{aligned}
 D &\cov T_x \xrightarrow{\ (j,n,y)\mapsto(j,\theta(y))\ } J\times W,\\
 D &\cov B_J \hookrightarrow J\times W .
\end{aligned}
\end{equation*}
The triples still cover the predecessor relation after pullback. By~\eqref{recursion} the first image is $E_W(\theta x)$, since precomposition with a cover preserves images. The second is $B_J$. Thus these are equal as subobjects in the completion, with their membership evidence. Write $q:J\cov I$ for the base cover and $b:I\to W$ for the classifier of $B$ viewed in $I\times W$. The equality of images just proved is $bq=\theta x$. Hence $q^*(b^*H)$ is the whole of $J$, so $b^*H$ is the whole of $I$. 

Now apply this to the universal family $B$ over $I=\Pow_s H$. Write $i:H\hookrightarrow W$ for the inclusion. Then the composite
\begin{equation*}
                 \Pow_s H \xrightarrow{\Pow_s i} \Pow_s W
                            \xrightarrow{\ \cong\ } W
\end{equation*}
factors through $i$ by the descent just proved. This exhibits $H$ as a subalgebra. Only the universal member family has to be small over its base. Initiality gives $H=W$.
\end{proof}

\paragraph{Why the maps have different roles.}
Suppose the ground category is nondegenerate. Then $\theta$ is not monic. The empty set and its singleton are distinct, but neither has a member of the form $p(n,y)$, so their images under $\theta$ are both empty.

Nor is $m$ a cover. Let $P$ be the partitioned assembly on $1+1$ with respective labels $0,1$. Taking the terminal assembly with constant label $0$, we see by the partitioned display criterion that $P$ is small. The two ground numerals give a monomorphism $P\hookrightarrow\nabla_0 V$ tracked by the constant zero program. Compose with $m$. The resulting mono into $W$ is small by the small diagonal of $W$. This member family determines a global $w:1\to W$ whose member object is $P$. If $m$ were a cover it would be an isomorphism, so $w=m(x)$ for a global $x$ of $\nabla_0 V$. By full faithfulness, $x$ comes from a ground element of $V$. Since $m$ is monic, its membership equation identifies $E_W(w)$ with the constant-labelled assembly on $E_V(x)$. An isomorphism from this assembly onto $P$ would give a ground surjection tracked on the single input $0$. Internally the tracker would have to return both $0$ and $1$ on that input, a contradiction. Thus the injective coding and the covering representation cannot be interchanged.

\subsection{Material generation in numerical realizability}

\begin{theorem}\label{materialreal}
For the initial algebras of Lemma~\ref{groundmono},
\begin{equation*}
         V\models\NID_\alpha\quad\Longleftrightarrow\quad W\models\NID_\alpha
\end{equation*}
for every fixed positive arity, for arbitrary small premises and for finitary premises.
\end{theorem}
\begin{proof}
First let $\alpha=k\ge1$ or $\alpha=*$. By Proposition~\ref{bridge} it suffices on each side to establish generation for systems whose atoms embed locally in the corresponding universe over the base. We check the atom families used in the two directions separately.

\emph{Preservation.}
Assume $V\models\NID_\alpha$. Locally the target atoms are $E_W(a)$ for some $a:I\to W$. Lift $a$ locally through $\theta$ and refine to a partitioned base $J$. Thus $a$ is now $\theta x$ for some $x:J\to\nabla_0 V$. Use the partitioned cover of $E_W(\theta x)$ by the triples in~\eqref{names} as the atom presentation at the start of Theorem~\ref{real}. Here the triples form a small partitioned assembly over $J$ with label $\pair{\iota(j),n}$. They cover the member family because this family is their image, by Lemma~\ref{groundmono}. Its presentation has ground code $(n,y)\mapsto p(n,y)$, injective over $J$. Distinct triples may represent the same member of $W$ and must still be kept distinct at this stage.

Saturation changes the rules. The further presentations of rules and predicates only pull back this family of atoms. Thus a ground code $c(s)$ remains available for each presented atom $s$, injective on each fibre. The ground system at a closure program has atoms $(s,v)$ in the family $Z$ of Section~\ref{numerical}. The map $(s,v)\mapsto p(v,c(s))$ again gives a code. This is the only family on which the proof invokes ground generation. Proposition~\ref{bridge} supplies it over the base of pairs $(i,e)$, before the closed test is specified. In particular the further context $\mathrm{Good}$ in the proof of Theorem~\ref{real} needs no code. The small family collected over the closure programs only reindexes the rows. The construction of the trackers and descent by Lemma~\ref{sat} now give the claim.

\emph{Reflection.}
Assume $W\models\NID_\alpha$. After a ground cover let $c$ code the ground atoms in $V$ over their base. Give these atoms and their base constant labels. Composing the constant-labelled code with $m$ embeds the lifted atoms in $W$ over the new base. For fixed arity the proof of Proposition~\ref{finiteback} changes only the rule data. Thus the restricted form of generation in $W$ suffices.

For arbitrary premises this last argument first gives ground singleton generation for atoms with codes. For Theorem~\ref{arbitraryback} we need precisely the instance of Lemma~\ref{indexfull} for $A\times\N\to A\to R$. Its proof uses only the auxiliary atoms $1+(A_r\times\N)$ over $r$. Code its distinguished point by the empty set and $(s,n)$ by $p(n,c(s))$. These codes are disjoint since a Kuratowski pair is inhabited. This supplies exactly the full family used to duplicate the rules. The lifted system still has the original constant-labelled atoms, so its generators exist by Proposition~\ref{bridge}. The proof of Theorem~\ref{arbitraryback} extracts the desired family. The duplicate indices need no codes. To see the order of the quantifiers, the full family is fixed over the rule parameters before $W$ supplies any rows. Only after a row $g$ is given do we restrict to the context $A_r\subseteq X_g$ and refine the relation $T_{g,r}$ of Section~\ref{reverse}. Every label in this refinement works in the row. No single-valued choice of a label for each atom is required. For an empty premise the empty relation itself is total and the corresponding duplicate rule still requires an answer.

\emph{Finitary premises.}
Both initial algebras satisfy bounded Separation, Strong Collection and Set Induction~\cite[Proposition~7.1]{I}. Strong Collection gives Replacement. The image of the small natural numbers object under the numeral map gives the least inductive set by natural number induction~\cite[proof of Proposition~7.2(3)]{I}. Internally the sets of lists of length $n$ on a set $S$ exist by induction, starting with the empty list and appending one entry by a product with $S$. Replacement and Union give the set of all finite lists. Apply the proof of Lemma~\ref{lists} internally in each universe and use the case $k=2$. In particular, a refining row through $[x]$ contains the empty list by downward closure. This gives the binary--finitary equivalence directly, without a hypothesis about list objects in arbitrary slices. Compare~\cite[Proposition~20]{H}.
\end{proof}

\begin{corollary}
In the setting of Lemma~\ref{groundmono}, if $V$ presents small families, so does $W$.
\end{corollary}
\begin{proof}
Present a small family in $\rt(\E)$ by a small partitioned assembly $S\to J$ after a base cover as in Lemma~\ref{presentation}. Write $\iota$ for the base label. In the ground category choose a cover $q:J'\cov J$ and a monomorphism $J'\times_J S\hookrightarrow J'\times V$ over $J'$ by Lemma~\ref{coding}. Label $j'$ by $\iota(qj')$. This makes $q$ an assembly cover, since the identity program returns a preimage label. The ground mono now gives a mono of assemblies
\begin{equation*}
           J'\times_J S\hookrightarrow J'\times\nabla_0 V.
\end{equation*}
The tracker projects the base label and supplies $0$ for the second component. It need not compute the code as an element of $V$.

Compose over $J'$ with the monomorphism $m$ of Lemma~\ref{groundmono}. The resulting subobject of $J'\times W$ is small over $J'$, hence is a member family. Composing the presenting covers gives the required presentation for the original small family.
\end{proof}

\clearpage
\printbibliography
\end{document}